\documentclass[11pt]{article}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\UU}{\mathcal U}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\cy}{\sum_{\rm cyc}}
\newcommand{\code}[1]{\texttt{#1}}
\title{The Sharp Approximation Ratio of the Planar Projection Median}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a finite planar multiset the total Euclidean distance to its projection median is at most $\sqrt{1+4/\pi^2}$ times the minimum total distance. This matches the lower bound of Durocher and Kirkpatrick. We recover the improvement over $4/\pi$ from the common intersection of disks defined by directional losses. The proof reduces to pairs and triangles and includes a complete integer interval certificate.
\end{abstract}

\section{Introduction}
Given a finite planar multiset $P=(p_i)_{i=1}^n$ of positive diameter, define
\[
 F_P(x)=\sum_i|p_i-x|,\qquad \OPT(P)=\min_x F_P(x)>0.
\]
The minimum exists by continuity and coercivity. Combining optimal facility locations on lines gives the projection median
\[
 q=\Pi(P)=2\E[u\,m(u)],\qquad m(u)=\operatorname{median}_i(u\cdot p_i),
\]
with $u$ uniform on the unit circle. We average the central pair for even $n$. Order statistics are continuous, hence so is $m$.

Durocher and Kirkpatrick \cite[Theorems 4--5]{DK05} (see also \cite{DK09}) placed the worst-case ratio between $\sqrt{1+4/\pi^2}$ and $4/\pi$. See \cite{BBT12,DLS17} for higher dimensions and weighted representations. In a uniformly rotated frame the coordinate-wise median $Z=u\,m(u)+u^\perp m(u^\perp)$ satisfies $\E Z=q$. Convexity gives $F_P(q)\le\E F_P(Z)$. Barak \cite[Appendix D]{Barak26} asks whether the sharp ratio at the mean location is strictly below the worst-case expected ratio $4/\pi$.

\begin{theorem}\label{main}
For every such $P$,
\[
 F_P(\Pi(P))\le c\,\OPT(P),\qquad
 \sup_P\frac{F_P(\Pi(P))}{\OPT(P)}=c=\sqrt{1+4/\pi^2}=1.185447\ldots .
\]
\end{theorem}

The gain $\delta=4/\pi-c>0$ comes from using one projected location for all pairs.

\section{Disks from projection losses}
For arbitrary unit vectors $v_i$ and a bounded measurable scalar function $t$ on the circle, put $x_i=u\cdot p_i$, $y_i=u\cdot v_i$ and
\[
 \ell_i(u,r)=|x_i-r|-y_i(x_i-r)\ge0,\qquad g_i=2\E\ell_i(u,t(u)).
\]

\begin{lemma}\label{disk}
Some $z$ satisfies $\delta|p_i-z|\le g_i$ for all $i$.
\end{lemma}

Take $t=m$ and $v_i$ along $p_i-q$, arbitrary at zero. Since $2\E[uu^{\mathsf T}]=I$, $2\E[y_i(x_i-m)]=|p_i-q|$. By median optimality, comparing with the projection of an optimizer $p^*$ and integrating the absolute cosine gives
\begin{align*}
 \delta\OPT(P)&\le\delta F_P(z)\le\sum_i g_i
 =2\E\sum_i|x_i-m|-F_P(q)\\
 &\le2\E\sum_i|u\cdot(p_i-p^*)|-F_P(q)
 =(4/\pi)\OPT(P)-F_P(q).
\end{align*}

Write $d_{ij}=|p_i-p_j|$, $S_{ij}=g_i+g_j-\delta d_{ij}$. On triples use cyclic permutations $(k,i,j)$ of $(0,1,2)$ and set
$2h_k=d_{ik}+d_{jk}-d_{ij}$, so $d_{ij}=h_i+h_j$.

\begin{lemma}\label{red}
Lemma~\ref{disk} follows if $S_{ij}\ge0$ for all pairs and
\begin{equation}\label{tri}
 \UU:=\cy\frac{S_{ij}}{2h_k}\ge\delta
\end{equation}
for every noncollinear triple.
\end{lemma}
\begin{proof}
For each triple find $z$ with
\begin{equation}\label{z}
 \delta(|p_i-z|+|p_j-z|)\le g_i+g_j
\end{equation}
for all pairs. For collinear points, including repetitions, take the middle point. Otherwise $h_k>0$ and $\alpha_k=S_{ij}/(2h_k\UU)$ are probability weights. At $z=\sum_k\alpha_k p_k$, convexity bounds the distance sum by $d_{ij}+2h_k\alpha_k\le d_{ij}+S_{ij}/\delta$.

Minimize $\max_i(|p_i-x|-g_i/\delta)$ at $x_0$ by coercivity. If the minimum is positive, active indices satisfy $p_i\ne x_0$. By the subgradient rule for a finite maximum, zero lies in the convex hull of their vectors $e_i=(p_i-x_0)/|p_i-x_0|$. By Carath\'eodory take positive weights summing to one on two or three active indices with $\sum_i\beta_i e_i=0$. Hence $\beta_i\le1-\beta_i$ by the triangle inequality and $x_0$ minimizes $\sum_i\beta_i|p_i-x|$ by convexity.

With two indices both weights equal $1/2$ and we take $z$ on their segment. With three, multiply \eqref{z} by $1/2-\beta_k$ and sum, giving coefficient $\beta_i$ at each index. In either case
\[
 \delta\sum_i\beta_i|p_i-x_0|\le\delta\sum_i\beta_i|p_i-z|\le\sum_i\beta_i g_i,
\]
contradicting positivity on the support.
\end{proof}

\section{The pair minimum}
The slopes of $\ell_i+\ell_j$ are $y_i+y_j$ plus $-2,0,2$ across the projections. The lesser endpoint value gives
\[
 m_{ij}:=\min_r(\ell_i+\ell_j)
 =|x_i-x_j|(1-|y_i+y_j|/2)-(y_i-y_j)(x_i-x_j)/2 .
\]
Coincident points have $S_{ij}\ge0$. Otherwise let $\phi_i,\phi_j,\eta$ be angles of $v_i,v_j,p_i-p_j$. Set
\begin{align*}
 D&=\sin((\phi_i-\phi_j)/2),&R&=|\cos((\phi_i-\phi_j)/2)|,\\
 b&=(\phi_i+\phi_j)/2+\pi/2-\eta,&
 \theta&=\operatorname{dist}(b,\pi\mathbb Z),\\
 A&=\cos\theta,& B&=B(\theta)=\tfrac2\pi(\cos\theta+\theta\sin\theta).
\end{align*}

\begin{lemma}\label{pair}
For $L_{ij}=c-D\cos b-RB$ we have
\[
 2\E m_{ij}=d_{ij}(\delta+L_{ij}),\qquad S_{ij}\ge d_{ij}L_{ij}\ge0.
\]
Moreover $L_{ij}\ge c-1$ if $D\cos b\le0$, and always
\begin{equation}\label{loss}
 L_{ij}\ge\frac{c^2-A^2-B^2+(|D|B-RA)^2}{2.38}.
\end{equation}
\end{lemma}
\begin{proof}
The half-difference of $v_i,v_j$ is $D$ times the unit vector at $\eta+b$. The half-sum has length $R$ along the perpendicular. Isotropy gives the signed term $-d_{ij}D\cos b$. The absolute product contributes $-d_{ij}R$ times
\[
 \frac2\pi\int_{-\pi/2}^{\pi/2}\cos s\,|\sin(s-\theta)|\,ds=B(\theta)
\]
by periodicity and reflection. Split at $\theta$ with signed primitive $-\cos(2s-\theta)/4-s\sin\theta/2$. Integrating the absolute cosine gives $4d_{ij}/\pi$.

On $[0,\pi/2]$, $B'=2\theta A/\pi\ge0$ and $B(\pi/2)=1$. Also
\[
 (A^2+B^2)'=2A[-\sin\theta+(4/\pi^2)\theta(A+\theta\sin\theta)]\le0,
\]
since $\theta\cot\theta+\theta^2$ increases to $\pi^2/4$. Its derivative times $\sin^2\theta$ is $\sin\theta\cos\theta-\theta\cos(2\theta)$, initially zero with derivative $2\theta\sin(2\theta)\ge0$.
Hence $H=|D|A+RB\le\sqrt{A^2+B^2}\le c$ by Cauchy--Schwarz. Rationalizing $c-H\le L_{ij}$ gives \eqref{loss} since $c+H\le2c<2.38$. Now use $g_i+g_j\ge2\E m_{ij}$.
\end{proof}

\section{A common scalar for three pairs}
For a noncollinear triple let $\lambda_k=1/(2h_k)$, $w_k=\lambda_i+\lambda_j$ and
\[
 T(u,r)=\cy\lambda_k(\ell_i+\ell_j)=\sum_k w_k\ell_k,\qquad
 E(u)=\min_r T(u,r)-\cy\lambda_k m_{ij}\ge0.
\]
Using $T(u,t(u))\ge\min_r T(u,r)$ and Lemma~\ref{pair} gives
\begin{equation}\label{ex}
 \UU\ge\UU_*:=2\E\min_r T-\delta\cy\lambda_k d_{ij}
 =\cy\lambda_k d_{ij}L_{ij}+2\E E(u).
\end{equation}
\begin{proposition}\label{prop}
For every noncollinear triangle and any three unit vectors, $\UU_*\ge\delta$.
\end{proposition}

Similarities preserve $\UU_*$ by changing direction and scaling and translating $r$ with the projections. Transform vectors by the orthogonal part. Order the angles $a_0\le a_1\le a_2=\pi-a_0-a_1$, reflect for counterclockwise order, direct $p_0p_1$ along the positive first axis and set the inradius to one. Incircle tangents from vertex $k$ sum along sides, so their lengths are $h_k$. Right triangles at tangency and directed edges give
\[
 h_k=\cot(a_k/2),\qquad(\eta_{12},\eta_{20},\eta_{01})=(-a_1,a_0,\pi)\pmod{2\pi}.
\]

\subsection{The middle projection}
Let $V=\sum_k w_kv_k$. For $x_i\le x_k\le x_j$ the interior slopes of $T$ are $u\cdot V-2\lambda_i,u\cdot V+2\lambda_j$ and outer slopes straddle zero. Since $h_0$ is largest, the middle $m_3$ minimizes $T$ in every direction if
\begin{equation}\label{tilt}
 |2h_0V|=\left|\cy(h_0/h_k)(v_i+v_j)\right|\le2.
\end{equation}
Ties follow by continuity.

In fact $Q=2\E[u m_3]=\sum_k(a_k/\pi)p_k$. Write $u=(\cos s,\sin s)$, $H=\max_i u\cdot p_i$. Off finitely many ties the maximizer is $Hu+H'u'$, with mean $2\E[uH]$ by periodic integration by parts since $H$ is continuous and $u''=-u$. Vertex $k$ maximizes on an arc of length $\pi-a_k$. Hence $2\E[uH]=\sum_k(\pi-a_k)p_k/(2\pi)$. The minimum gives the same vector by reversal. Subtract both from $\sum p_i$ to obtain $Q$.

At $m_3$ each pair's absolute deviations sum to $|x_i-x_j|$. Hence under \eqref{tilt}, with $\rho_k=|p_k-Q|$,
\begin{equation}\label{shape}
 \UU_*=\cy c\lambda_k d_{ij}-\sum_k w_k v_k\cdot(p_k-Q)
 \ge J:=\cy(c\lambda_k d_{ij}-w_k\rho_k).
\end{equation}
Expanding $Q-p_k$ along the incident edges gives
\[
 \rho_k^2=X^2+Y^2+2XY\cos a_k,\quad X=d_{ki}a_i/\pi,\quad Y=d_{kj}a_j/\pi.
\]

\subsection{All directions}
Modulo reversal take the sector $x_i\le x_k\le x_j$ for each cyclic triple. Write its direction as $\gamma_k+t$, where
\[
 (\gamma_0,\gamma_1,\gamma_2)=(\pi/2,3\pi/2-a_1,3\pi/2+a_0),\qquad 0\le t\le a_k.
\]
Indeed $\gamma_k$ is a quarter turn from $p_i-p_k$ and the ray to $j$ turns through $a_k$ from that to $i$. Thus
\[
 D_i=x_k-x_i=d_{ik}\sin t,\qquad D_j=x_j-x_k=d_{jk}\sin(a_k-t).
\]
Distinct middle indices in the interiors and total length $\pi$ give coverage.
Write $s_k=y_i+y_j$ cyclically, $s^\pm=\max(0,\pm s)$ and set
\[
 (G_i,Y_i,Z_i)=D_i(1/h_k,1/h_i,1/h_j),\quad
 (G_j,Y_j,Z_j)=D_j(1/h_k,1/h_j,1/h_i).
\]
At $x_i,x_k,x_j$ the respective values of $2(T-\cy\lambda_k m_{ij})$ are
\begin{equation}\label{three}
\begin{aligned}
 P_L&=(2-s_i)Y_i+s_k^-(G_i+G_j)+s_j^- Z_i+s_i^- Z_j,\\
 P_M&=s_k^+G_i+s_k^-G_j+s_j^+Z_i+s_i^-Z_j,\\
 P_R&=(2+s_j)Y_j+s_k^+(G_i+G_j)+s_j^+ Z_i+s_i^+ Z_j.
\end{aligned}
\end{equation}
A pair of projected length $d$ and interior slope $s$ pays excess $s^-d,s^+d$ at its endpoints, adding $2-s,2+s$ per unit farther left or right. At $x_k$ pair $ij$ pays $s_k^+D_i+s_k^-D_j$. Divide each excess by the opposite tangent length.

The outer slopes ensure a minimum at a breakpoint. Since $E(-u)=E(u)$ by negating $r$, \eqref{ex} becomes
\begin{equation}\label{sector}
 \UU_*=\cy\frac{h_i+h_j}{2h_k}L_{ij}
 +\cy\frac1\pi\int_0^{a_k}\min(P_L,P_M,P_R)\,dt .
\end{equation}

\section{Integer interval verification}
Appendix~\ref{code} verifies Proposition~\ref{prop} on closed boxes. Integer endpoints enclose real angles in units $\pi/M$ and scalars in units $1/S$, $M=2^{16}$, $S=2^{32}$. Integers are unbounded. The operations \code{//}, \code{ceildiv} round down and up, and \code{isqrt} floors the square root.

\subsection{Elementary enclosures}
For $T_0=10^{20}$ we use
\begin{align*}
 314159265358979323846&<T_0\pi<314159265358979323847,\\
 0.6366197723&<2/\pi<0.6366197724,\\
 1.1854470&<c<1.19,\qquad 0<\delta<0.0877925.
\end{align*}
Substitute $\sum_{j=0}^{17}(-1)^j x^{2j+1}/(2j+1)$ with remainder in $[0,x^{37}/37]$ in Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$. The rest follows by substitution and squaring positive sides. Thus $\code{C}\le Sc$ and $\code{GOAL}\ge S\delta$.

Each cosine entry differs from $S\cos(k\pi/M)$ by less than two. For $0\le k\le M/2$, $\code{x}/T_0$ has error below $2/T_0$ and the scaled square has error below $8/T_0$ in real units. The square is below $2.5$ and absolute terms are at most two. In units $1/T_0$ the term errors satisfy
\[
 e_0=0,\quad e_n\le(2.5e_{n-1}+16)/((2n)(2n-1))+1\le1.25e_{n-1}+9
\]
by flooring. Their sum through $n=13$ is below $10^5$. The tail is at most $1.58^{28}/28!<10^{-22}$. Together these cost less than one scalar unit before the final floor. Reflection preserves the bound.

If an interval meets $M+2M\mathbb Z$, \code{lower\_cos} returns $-S$. Otherwise use the smaller endpoint entry minus two clipped at $-S$, since no interior minimum occurs. Negation after a half turn gives upper bounds, a quarter turn shift gives sine.

\paragraph{Boundary boxes.}
Round half angles outward. For $h_k$ divide nonnegative cosine by sine bounds in reverse order, clipping lower cosine at zero. Nonpositive lower sine gives upper endpoint $+\infty$ (\code{None}). For $h_i/h_k$ divide lower numerator by upper denominator, returning zero for infinite denominator. This covers all $0<a_k<\pi$ even as $h_0\to\infty$ or $h_2\to0$. Only shapes bounded away from degeneracy use two-sided ratios.

\subsection{Shape search}
Put $m_0=\lfloor M/6\rfloor$. For $a_0\ge m_0\pi/M$, \code{middle\_certificate} verifies $J\ge\delta$ starting at
\[
 [m_0,\lfloor M/3\rfloor+1]\times[m_0,\lfloor5M/12\rfloor+1].
\]
Indeed $a_0\le\pi/3$ and $a_1\le(\pi-a_0)/2$ with $(M-m_0)/2=27307$. Discard boxes forcing $a_0>a_1$ or $a_0+2a_1>\pi$ and enclose $a_2$ by subtraction.

In \code{middle\_test}, $x,y$ bound $MSX,MSY$ above. For upper cosine bound $z/S$, take $p=xy$ if $z\ge0$, otherwise the lower product. Then
\[
 S^2\rho_k^2\le(x^2+y^2+2zp/S)/M^2.
\]
The two floors combine since $\lfloor(n+\lfloor t\rfloor)/d\rfloor=\lfloor(n+t)/d\rfloor$ for integers $n,d$ with $d>0$. Flooring preserves the floor square root, so adding one bounds $S\rho_k$ above. Round positive terms in \eqref{shape} down and subtracted terms up using opposite denominator bounds. Accept if the lower bound on $SJ$ reaches \code{GOAL}, else split the longer side, first on ties.

\subsection{Five-parameter search}
The initial box in $a_0,a_1,\phi_0,\phi_1,\phi_2$ is
\[
 [0,\lfloor M/3\rfloor+1]\times[0,M/2]\times[0,2M]^3.
\]
For first intervals $[l,h],[r,s]$, angle order requires $3l\le M$, $l\le s$, $l+2r\le M$. Discard failures. For evaluation tighten to
\[
 [l,\min(h,s,M-2r)],\qquad [\max(l,r),\min(s,\lceil(M-l)/2\rceil)].
\]

\paragraph{Pairs.}
Enclose $b$ by interval arithmetic. Opposite weak signs throughout for $D,\cos b$ permit returning $\code{C}-S$. Otherwise bound distance to $M\mathbb Z$ by endpoint extrema, including zero if a multiple occurs and $M/2$ for a half-integer multiple. Call these bounds \code{low}, \code{high}. Use
\[
 B(t\pi/M)=(2/\pi)\cos(t\pi/M)+(2t/M)\sin(t\pi/M).
\]
In \eqref{loss}, \code{amax} bounds the maximum absolute cosine of $b$, hence the cosine at \code{low}. Use upper $B$ at \emph{low} too in \code{deficit}, since $A^2+B^2$ decreases. For \code{cross} take the maximum of zero and lower bounds for both signs of $|D|B-RA$ using monotonicity of $B$. Both have scale $S^2$. Add $\lfloor\code{cross}^2/S^2\rfloor$ to \code{deficit} and divide downward by $\lfloor2.38S\rfloor+1$ to bound $SL_{ij}$ below. Multiply by lower ratios as in \eqref{sector}, rounding down. Accept at \code{GOAL} by nonnegativity.

\paragraph{Middle projection.}
Only for $l\ge m_0$ enclose \eqref{tilt} componentwise. Multiply negative endpoints by upper ratios for lower bounds and lower ratios for upper bounds, reversing for positive endpoints. Round outward. If squared absolute upper bounds sum to at most $4S^2$, apply the shape search.

\paragraph{Integrals.}
Let $W$ be the largest original width weighted respectively by $4,3,1,1,1$. For $W\le M/4$ use $N=12,24,64$ according as $W\ge M/16$, $M/64\le W<M/16$, $W<M/64$. Divide each actual sector into $N$ equal parts. For $a_k$ enclosed by $[L,U]$, part $f$ starting at index zero lies in
\[
 [\lfloor Lf/N\rfloor,\lceil U(f+1)/N\rceil].
\]
Use part $N-1-f$ for $a_k-t$, also writing $\gamma_1+t=3\pi/2-(a_1-t)$. Enclose projections by interval cosines. Multiply the lower sine bound for $t$, clipped at zero, by lower bounds for
\[
 1+h_i/h_k,\qquad 1+h_k/h_i,\qquad (h_i+h_k)/h_j
\]
to bound $G_i,Y_i,Z_i$ below at scale $S^2$. Exchange $i,j$ and use the complementary sine for the other three. All coefficients in \eqref{three} have nonnegative lower bounds since projection intervals lie in $[-1,1]$ in real units. For $s\in[l,h]$ use $\max(0,l),\max(0,-h)$ for $s^+,s^-$. Let $b_f$ be the minimum of the three resulting bounds at scale $S^3$. Even across switches of minimizer,
\[
 \left\lfloor\frac{L\sum_f b_f}{NMS^2}\right\rfloor
 \le\frac S\pi\int_0^{a_k}\min(P_L,P_M,P_R)\,dt
\]
since each part has length at least $L\pi/(MN)$. Add sectors to the pair bound, accepting at \code{GOAL}. Otherwise split the first coordinate attaining $W$.

\paragraph{Example at the boundary.}
On the leaf
\[
 [0,2730]\times[28672,32768]\times[81920,98304]\times[114688,131072]^2
\]
we have $Sh_0\in[65544585603,\infty)$, so lower ratios with denominator $h_0$ vanish. The pair bound is zero. With $N=12$, sectors $2,1$ give $4523296+398937494>377065917=\code{GOAL}$.

\begin{proof}[Proof of Proposition~\ref{prop}]
Split original intervals at floor midpoints included in both children. An unresolved unsplittable box raises an exception. Both searches finish. Of $130761$ shape boxes, $64271$ pass, $65380$ split and $1110$ are discarded (each split adds two visits). The full search discards $744$, certifies $6525$ by pairs, $3518$ by \eqref{tilt}, $17935$ by integration and splits $28721$. Thus every feasible point lies in a certified leaf with $\UU_*\ge\code{GOAL}/S\ge\delta$.
\end{proof}
By \eqref{ex} this proves \eqref{tri}. Lemmas~\ref{pair} and~\ref{red} now yield Lemma~\ref{disk}, completing the upper bound.

\section{Sharpness}
Following \cite[Theorem 5]{DK05}, take $m$ copies each of $(0,\pm1)$ and one $(R,0)$, $R>0$. The median projection is $Ru_1$ clipped to $[-|u_2|,|u_2|]$. Reflection gives $q=(b_R,0)$. As $R\to\infty$, bounded convergence gives $b_R\to2\E|u_1u_2|=2/\pi$ by integrating $|\sin(2s)|$. Pairing opposite copies and testing the origin give
\[
 2m\le\OPT(P)\le2m+R,\qquad F_P(q)=2m\sqrt{1+b_R^2}+|R-b_R|.
\]
First letting $m\to\infty$ at fixed $R$ gives ratio $\sqrt{1+b_R^2}$, then $R\to\infty$ gives $c$. This proves Theorem~\ref{main}.

\bibliographystyle{plain}
\bibliography{refs}

\clearpage
\appendix
\section{Complete integer certificate}\label{code}
Run with Python 3.9 or later (standard library only). For the counts see the proof of Proposition~\ref{prop}.
{\footnotesize
\begin{verbatim}
"""Integer certificate for the normalized triangle inequality in PROOF_NOTE.md.
Run with Python 3.9+ (standard library only). All intervals are closed.
"""
from math import isqrt

M = 2**16                 # pi in angular units
S = 2**32                 # one in scalar units
C = 11854470*S//10**7     # lower bound on c
GOAL = (877925*S + 10**7-1)//10**7  # upper bound on delta
TRIPLES = ((0,1,2), (1,2,0), (2,0,1))  # (k,i,j)

def ceildiv(a,b):
    return -((-a)//b)

def cosine_table():
    T = 10**20
    out = [0]*(2*M)
    for k in range(M//2 + 1):
        x = 314159265358979323846*k//M
        square = x*x//T
        value = term = T
        for n in range(1,14):
            term = term*square//(T*(2*n)*(2*n-1))
            value += (-1)**n * term
        z = value*S//T
        out[k] = out[-k] = z
        out[M-k] = out[M+k] = -z
    return out

COS = cosine_table()

def lower_cos(l,h):
    if (l-M)%(2*M) == 0 or (l-M)%(2*M)+h-l >= 2*M:
        return -S
    return max(-S, min(COS[l%(2*M)], COS[h%(2*M)]) - 2)

def cos(l,h):
    return lower_cos(l,h), -lower_cos(l+M,h+M)

def sin(l,h):
    return cos(l-M//2,h-M//2)

def add(a,b):
    return a[0]+b[0], a[1]+b[1]

def sub(a,b):
    return a[0]-b[1], a[1]-b[0]

def half(a):
    return a[0]//2, (a[1]+1)//2

def least_abs(a):
    return max(0,a[0],-a[1])

def most_abs(a):
    return max(-a[0],a[1])

def tangent_length(angle):
    t = half(angle)
    c,d = cos(*t)
    a,b = sin(*t)
    return max(c,0)*S//b, ceildiv(d*S,a) if a>0 else None

def split(box,index):
    l,h = box[index]
    mid = (l+h)//2
    if not l < mid < h:
        raise ArithmeticError(box)
    for part in [(l,mid),(mid,h)]:
        yield box[:index]+(part,)+box[index+1:]

def middle_test(angles,lengths):
    total = 0
    for k,i,j in TRIPLES:
        a,b = lengths[k]
        d,e = lengths[i]
        f,g = lengths[j]
        x = (b+e)*angles[i][1]
        y = (b+g)*angles[j][1]
        z = cos(*angles[k])[1]
        xy = x*y if z>=0 else (a+d)*angles[i][0]*(a+f)*angles[j][0]
        r = 1+isqrt((x*x+y*y+2*z*xy//S)//(M*M))
        total += C*(d+f)//(2*b) - ceildiv(r*S,2*d) - ceildiv(r*S,2*f)
    return total >= GOAL

def middle_certificate():
    stack = [((M//6, M//3+1), (M//6,5*M//12+1))]
    count = passed = 0
    while stack:
        box = a,b = stack.pop()
        count += 1
        if a[0]>b[1] or a[0]+2*b[0]>M:
            continue
        angles = a,b,sub((M,M),add(a,b))
        if middle_test(angles,tuple(map(tangent_length,angles))):
            passed += 1
        else:
            stack.extend(split(box, 0 if a[1]-a[0]>=b[1]-b[0] else 1))
    print("Middle case: visited, certified",count,passed,flush=True)

def b_bounds(t):
    x,y = COS[t], COS[M//2-t]
    return (6366197723*max(0,x-2)//10**10 + 2*t*max(0,y-2)//M,
            ceildiv(6366197724*(x+2),10**10) + ceildiv(2*t*(y+2),M))

def distance_mod_pi(x):
    return min(x%M,(-x)%M)

def pair_bound(vi,vj,edge):
    # m is the direction of the rotated mean angle relative to the edge.
    l,h = sub(add(half(add(vi,vj)),(M//2,M//2)),edge)
    d = sin(*half(sub(vi,vj)))
    r = cos(*half(sub(vi,vj)))
    a = cos(l,h)
    if (d[1]<=0<=a[0]) or (a[1]<=0<=d[0]):
        return C-S
    low = 0 if ceildiv(l,M)*M<=h else min(distance_mod_pi(l),distance_mod_pi(h))
    high = M//2 if ceildiv(l-M//2,M)*M+M//2<=h else max(distance_mod_pi(l),distance_mod_pi(h))
    amin,amax = least_abs(a),most_abs(a)
    blo,bhi = b_bounds(low)
    cross = max(0, least_abs(d)*blo-most_abs(r)*amax,
                least_abs(r)*amin-most_abs(d)*b_bounds(high)[1])
    deficit = max(0, C*C-amax*amax-bhi*bhi)
    return (deficit+cross*cross//(S*S))//(238*S//100+1)

def middle_optimal(v,lengths):
    # Twice the tilt times h_0.
    norm2 = 0
    for fun in (cos,sin):
        components = [fun(*t) for t in v]
        lo = hi = 0
        for k,i,j in TRIPLES:
            l,h = add(components[i],components[j])
            a,b = lengths[k]
            d,e = lengths[0]
            lo += l*e//a if l<0 else l*d//b
            hi += ceildiv(h*e,a) if h>0 else ceildiv(h*d,b)
        norm2 += max(-lo,hi)**2
    return norm2<=4*S*S

def sector(k,i,j,angles,v,ratio,N):
    a,b,c = angles
    start = ((M//2,M//2),sub((3*M//2,)*2,b),add((3*M//2,)*2,a))[k]
    low,high = angles[k]
    result = 0
    bounds = [(low*f//N,ceildiv(high*(f+1),N)) for f in range(N)]
    gaps = [max(0,lower_cos(l-M//2,h-M//2)) for l,h in bounds]
    for f,t in enumerate(bounds):
        u = add(start,t) if k!=1 else sub((3*M//2,)*2,bounds[N-1-f])
        vi = cos(*sub(v[i],u))
        vj = cos(*sub(v[j],u))
        vk = cos(*sub(v[k],u))
        si,sj,sk = add(vj,vk),add(vi,vk),add(vi,vj)
        g,bg = gaps[f],gaps[N-1-f]
        # Distances from i and j to k divided by each h, in units of S^2.
        gi,gj = g*(S+ratio[i][k]),bg*(S+ratio[j][k])
        yi,yj = g*(S+ratio[k][i]),bg*(S+ratio[k][j])
        zi,zj = g*(ratio[i][j]+ratio[k][j]),bg*(ratio[j][i]+ratio[k][i])
        ip,im = max(0,si[0]),max(0,-si[1])
        jp,jm = max(0,sj[0]),max(0,-sj[1])
        kp,km = max(0,sk[0]),max(0,-sk[1])
        left = (2*S-si[1])*yi + km*(gi+gj) + jm*zi + im*zj
        right = (2*S+sj[0])*yj + kp*(gi+gj) + jp*zi + ip*zj
        middle = kp*gi + km*gj + jp*zi + im*zj
        result += min(left,middle,right)
    return result*low//(N*M*S*S)

def certificate():
    stack = [((0,M//3+1),(0,M//2))+((0,2*M),)*3]
    counts = [0]*5
    while stack:
        box = stack.pop()
        (l,h),(r,s),*v = box
        if 3*l>M or l>s or l+2*r>M:
            counts[0] += 1
            continue
        a,b = (l,min(h,s,M-2*r)), (max(l,r),min(s,(M-l+1)//2))
        angles = a,b,sub((M,M),add(a,b))
        lengths = tuple(map(tangent_length,angles))
        ratio = [[0 if d is None else u*S//d for _,d in lengths] for u,_ in lengths]
        edges = (sub((0,0),b),a,(M,M))
        total = 0
        for k,i,j in TRIPLES:
            loss = pair_bound(v[i],v[j],edges[k])
            total += loss*(ratio[i][k]+ratio[j][k])//(2*S)
        if total>=GOAL:
            counts[1] += 1
            continue
        if l>=M//6 and middle_optimal(v,lengths):
            counts[2] += 1
            continue
        widths = [(y-x)*w for (x,y),w in zip(box,(4,3,1,1,1))]
        size = max(widths)
        if size<=M//4:
            N = 12 if size>=M//16 else 24 if size>=M//64 else 64
            for k,i,j in reversed(TRIPLES):
                total += sector(k,i,j,angles,v,ratio,N)
                if total>=GOAL:
                    break
            if total>=GOAL:
                counts[3] += 1
                continue
        counts[4] += 1
        stack.extend(split(box,widths.index(size)))
    print("All cases: empty, pair, middle, integral, split",counts)

if __name__ == "__main__":
    middle_certificate()
    certificate()
\end{verbatim}
}
\end{document}